\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{15334A}
\definecolor{link}{HTML}{006862}
\usepackage[bookmarks=false,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={A further improvement of the upper bound for Erdős problem \#357},pdfauthor={Jannik Wappler}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\E}{Erd\H{o}s}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\src}[1]{\textcolor{link}{[#1]}}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} A further improvement of the upper bound\\[3pt]
for \E{} problem \#357\par}
\medskip
{\large Jannik Wappler\par}
{\small Preliminary version \enspace$\cdot$\enspace 29 December 2026\par}
\medskip
\begin{minipage}{.93\linewidth}\small\itshape
\textbf{AI disclosure.} Under the author's direction, OpenAI Codex developed the
argument, wrote the verification programs and drafted this paper. Google Gemini
independently audited the earlier argument and, in a second audit, its combination
with Sonny's method. The latter included a third independent implementation.
These audits covered the underlying work, not the final manuscript.
There has been no human review. The improvement has not been formalised in Lean.
\end{minipage}
\end{center}

\begin{abstract}
Let $f(n)$ be the maximum length of a strictly increasing list in
$\{1,\ldots,n\}$ whose nonempty consecutive sums are all distinct.
We prove $f(n)\le (2471/5120)n+O(\sqrt n)$ by applying pair--triple
interlacing to the automaton and integer potential of Sonny's Theorem~B
\src{10}. The decrease from $139/288$ is small, exactly $1/46080$.
A finite check shows that every ten-step walk inside a recurrent component
of the tight graph violates a necessary condition for simultaneous equality
in two packing estimates. This forces a positive loss on a short part of
the scan. The question whether $f(n)=o(n)$ remains open.
\end{abstract}

\section{Problem and prior bounds}
For $1\le a_1<\cdots<a_m\le n$, require the map
$(i,j)\mapsto\sum_{k=i}^j a_k$ to be injective on $1\le i\le j\le m$.
\E{} and Harzheim asked about the growth of the maximum $m=f(n)$
\src{1,2}. Even a very small positive linear upper coefficient would
leave their density question unresolved.

Hegyv\'ari's work gives the coefficient $2/3$ \src{3}.
The estimate of Coppersmith and Phillips \src{4} gives $2/3-1/512$,
since a singleton cannot equal a sum of earlier consecutive terms.
For the half-density estimates see \src{5,6}. Snively \src{7} obtained
$44273/90000$. The Lean-verified coefficient $35/72$ is due to the
project directed by grigiq, which credits Anthropic's Claude in Claude
Code with the proof and formalisation \src{8}. We use its distinction
between holes and free slots. For lower bounds and related problems see
\src{9,11,12}.

Sonny \src{10} obtained $16/33$ in Theorem~A and $139/288$ in
Theorem~B. We retain the entire finite transition system of Theorem~B.
The gain comes from asking which missing values can actually be produced
by smaller terms of the list.

\begin{theorem}
For the maximum defined above,
\[
 f(n)\le\left(\frac{139}{288}-\frac1{46080}\right)n+O(\sqrt n)
       =\frac{2471}{5120}\,n+O(\sqrt n).
\]
\end{theorem}

The proof compares two ways to fill the upper half of the integer
interval. Near equality would force many adjacent pairs and triples
from a single lower interval to fill prescribed gaps. Their sums must
alternate after rescaling. We show that this requirement is incompatible
with long stretches of equality in Sonny's potential inequality.
\newpage
\section{Sonny's framework and the two deficits}

Let $A=\{a_1,\ldots,a_m\}$. Throughout, intervals represent their integer
points. Put $I_j=(n/(j+1),n/j]$. A \emph{hole} is an integer of
$(n/2,2n/3]$ missing from $A$. A \emph{slot} is an integer of $(3n/4,n]$
neither in $A$ nor equal to the sum of two consecutive terms in $I_2$.
Write $H,S$ for the respective counts.

\paragraph{The three streams.}
At step $q$ Sonny's automaton \src{10, Theorem B} reads membership in
$A$ on three moving windows. Each window consists of remembered
bits followed by fresh bits. Advance by the number of fresh bits, keeping
the indicated memory length at the right end.
\begin{center}
\begin{tabular}{@{}ccrcl@{}}
\toprule
Stream & Start & Memory & Fresh positions & Weight per fresh one\\
\midrule
$X$ & $3q-9$ & 9 & $3q,\ldots,3q+2$ & 1\\
$Y$ & $4q-9$ & 6 & $4q-3,\ldots,4q$ & 2\\
$Z$ & $6q-11$ & 6 & $6q-5,\ldots,6q$ & 1\\
\bottomrule
\end{tabular}
\end{center}
Let $w$ be the total fresh weight. Sonny bounds the mean score by
$51/4$ using an integer potential. We will account for the unused part
of this inequality. To relate it to $m$ we replace Sonny's three packing
inequalities by two choices of runs, with a common error allowance.

\paragraph{Packing by starting position.}
Put $r=\ceil{\sqrt n}$ and
\[
 D=\ceil{n/2}+2r+6-m,\qquad u=D-H,\quad v=D-S.
\]
Use the two rows separately. In $I_j$ start a run of the specified length
at each term where it fits within $I_j$. For terms at most $n/5$, discard
those at most $r$ and the last $r$ starts in this band. From every remaining
start take the shortest run exceeding the indicated threshold.
\begin{center}
\begin{tabular}{@{}lcccccl@{}}
\toprule
Choice & $I_1$ & $I_2$ & $I_3$ & $I_4$ & Threshold & Missed values\\
\midrule
First  & 1 & 2 & 3 & 4 & $4n/5$ & all holes\\
Second & 1 & 2 & 2 & 3 & $8n/15$ & all slots\\
\bottomrule
\end{tabular}
\end{center}
Each retained small start reaches its threshold within $r$ terms since
$r^2\ge n$ and the terms exceed $r$. The overshoot is at most $n/5$.
At most $2r$ small starts and at most $0+1+2+3=6$ other starts are
discarded. Each row therefore hits at least $m-2r-6$ distinct integers
in $(n/2,n]$, leaving at most $D$ misses.

\paragraph{Why two choices?}
In the first row the pairs in $I_2$ compete with singletons for places
at the top of the interval. Below those places the row leaves every
hole unused. In the second row, changing the run lengths moves the
contribution of $I_3$ down to the holes and leaves the slots unused.
The same list must admit both packings. We will apply the error
allowance to each row separately, without assuming that runs selected
in different rows are distinct.
\newpage
\section{Interlacing and the short scan}

Call a hole \emph{realised} if it is the sum of an adjacent pair in $I_3$,
and a slot \emph{realised} if it is the sum of an adjacent triple in $I_3$.
In the first row every nonsingleton sum exceeds $2n/3$. A slot at most
$4n/5$ can only be hit by a triple in $I_3$, since length four in $I_4$
already gives a sum strictly above $4n/5$. In the second row, sums
from $I_3,I_4$ are at most $2n/3,3n/4$ respectively, and the threshold
rule gives at most $11n/15$. Thus slots are missed. A hole at most
$8n/15$ can only be hit by an $I_3$ pair, since an $I_4$ triple exceeds
$3n/5$. The two bands are disjoint. Consequently $u,v\ge0$ and
\begin{align*}
 \#\{\text{unrealised slots through }4n/5\}&\le u,\\
 \#\{\text{unrealised holes through }8n/15\}&\le v.
\end{align*}

\begin{lemma}
Between any two realised holes in the order obtained by scaling holes
by three and slots by two there is a slot. Between any two realised slots
there is a hole.
\end{lemma}
\begin{proof}
List $A\cap I_3$ in order as $b_1,\ldots,b_d$. These terms are consecutive
in the full list. Write $h_i=b_i+b_{i+1}$ for $1\le i<d$ and
$t_i=h_i+b_{i+2}$ for $1\le i<d-1$. The pairs lie in $(n/2,2n/3]$
and the triples in $(3n/4,n]$. Injectivity rules out any singleton
representation and, for triples, any pair representation. Thus the
$h_i$ are holes and the $t_i$ are slots. For every defined triple,
\[
 2t_i-3h_i=2b_{i+2}-b_i-b_{i+1}>0,\qquad
 3h_{i+1}-2t_i=b_{i+1}+b_{i+2}-2b_i>0.
\]
For $i<j$, use $t_i$ between $h_i$ and $h_j$, or $h_{i+1}$ between
$t_i$ and $t_j$. In each application the indices exist, even for the
first or last pair. With fewer than two objects of the relevant type
the assertion is vacuous.
\end{proof}

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(320,50)
\put(5,25){\vector(1,0){310}}
\color{ink}
\multiput(24,25)(132,0){3}{\circle*{5}}
\put(24,37){\makebox(0,0){$3h_i$}}
\put(156,37){\makebox(0,0){$3h_{i+1}$}}
\put(288,37){\makebox(0,0){$3h_{i+2}$}}
\color{link}
\put(101,25){\circle{6}}
\put(211,25){\circle{6}}
\put(101,11){\makebox(0,0){$2t_i$}}
\put(211,11){\makebox(0,0){$2t_{i+1}$}}
\end{picture}

{\small Scaled pair sums (filled) and triple sums (open), in order only.}
\end{center}
The lemma imposes no alternation on \emph{all} missing values. If an
interval between two holes contains no possible triple, at least one
endpoint is unrealised. This is the exception we charge below.

\paragraph{Endpoints.}
Use the full scan $\floor{n/8}+1\le q\le\floor{n/6}$ and the short scan
\[
 \floor{n/8}+2\le q\le\floor{2n/15}.
\]
Assume $n\ge233$ henceforth. For $233\le n\le239$ the two short
endpoints are 31. For $n\ge240$ the difference before taking floors is
$n/120\ge2$. At $n=232$ the short scan is empty. Smaller $n$ are covered
by increasing the absolute error constant.

All full windows are in $[1,n]$. On the short scan, $q>n/8+1$ gives
$3q>3n/8$, $4q-3>n/2$ and $6q-5>3n/4$. The last fresh positions
are at most $2n/5+2\le n/2$, $8n/15$ and $4n/5$. Thus the first
stream lies in $I_2$ on fresh positions, and both deficit estimates
apply throughout the other two fresh streams.
\newpage
\section{The automaton check}

\paragraph{Transitions.}
A state records the three memories. For every choice of fresh bits, form
the full windows. Reject a choice if the following pairs of run lengths
give any equal sums in the indicated windows.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Streams & Lengths & Values of $k$ & Shift of right sum\\
\midrule
$X,Y$ & $4k,3k$ & $1,2$ & $9k$\\
$X,Z$ & $2k,k$ & $1,\ldots,5$ & $7k$\\
$Y,Z$ & $3k,2k$ & $1,2,3$ & $5k$\\
\bottomrule
\end{tabular}
\end{center}
A run consists of consecutive \emph{present} positions, allowing zeros
between them. Every such run is consecutive in the list because a window
is an interval. The lengths being compared differ, so a valid list always
passes. For zero-based positions the shifts follow by subtracting the
window starts. For instance $3k(4q-9)-4k(3q-9)=9k$.
Apply the same tests where they fit to the memories alone to define
valid states. The successor consists of suffixes of the full windows.
Only the listed collisions are tested. Ignoring others can only enlarge
the set of walks that must be ruled out.

Write $x,y,z$ for the three memory integers, earliest bit least significant.
Use Sonny's potential $\phi$ at index $4096x+64y+z$. The programs check
that its nonnegative entries correspond precisely to valid states, with
values at most 17, and that every legal transition $s\to s'$ has
\[
 e=51+\phi(s)-\phi(s')-4w\ge0. \tag{1}
\]
Call an edge \emph{tight} if $e=0$.

\paragraph{Local tests on a walk.}
Take ten successive short-scan steps beginning at $q$. Subtract
$3q,4q,6q$ from the fresh positions in the respective streams. Their
ranges become $[0,29],[-3,36],[-5,54]$. Let $F$ be the set of occupied
first positions and $B$ the set of missing middle positions. Let $P$ be
the missing last positions after deleting all sums of two adjacent
elements of $F$. Every true slot in that range belongs to $P$. Put
\[
 C=\{t\in P:2\min F\le t\le2\max F\},
\]
taking $C=\varnothing$ when $F$ is empty. Every member of $C$ is a
true slot. Indeed, any representing pair would strictly straddle $t/2$.
If its left endpoint lay outside the observed interval, $\min F$ would
lie strictly between the endpoints. The right-hand case uses $\max F$.
Both contradictions hold also when the midpoint equals the observed
extreme. If both endpoints lie inside, their sum was already deleted.

The translations preserve the sum test and the comparison of $3h$
with $2t$. If all holes and slots in the block are realised, Lemma~1
therefore forces the following tests.
\begin{enumerate}
\item[(H)] For each adjacent $l<r$ in $B$, some $t\in P$ satisfies $3l<2t<3r$.
\item[(S)] For each adjacent $l<r$ in $C$, some $h\in B$ satisfies $2l<3h<2r$.
\end{enumerate}
Neither witness can fall outside the block, since
$\tfrac32[-3,36]\subset[-5,54]$ and $\tfrac23[0,54]\subset[-3,36]$.
\newpage
\paragraph{Exhaustion.}
Among $2^{21}$ memories there are $635\,697$ valid states.
Testing the $2^{13}$ fresh choices per valid state, grouped by the three
pairwise compatibility tests, gives $1\,050\,839\,511$ legal edges,
of which $988\,116$ are tight. There are no tight self-loops.
For each nonsingleton strongly connected component of the tight graph,
enumerate every internal walk of ten edges from every starting vertex,
allowing repeats. The last rejection column counts failures of (S)
only after (H) passes.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Vertices & Walks & Fail (H) & Fail (S) only & Pass both\\
\midrule
4 & 4 & 4 & 0 & 0\\
6 & 32 & 32 & 0 & 0\\
73 & $16\,126$ & $10\,285$ & $5\,841$ & 0\\
\midrule
Total & $16\,162$ & $10\,321$ & $5\,841$ & 0\\
\bottomrule
\end{tabular}
\end{center}
\paragraph{How to reproduce the enumeration.}
For each pair of streams, store the compatible full masks as rows of
bits. Fix the two full masks in $X,Y$. If compatible, intersect their
rows for $Z$ and visit every set bit. Each triple of full masks uniquely
specifies the source and fresh bits, so this partitions the search.
The second implementation instead fixes all three memories before
choosing the fresh bits. It uses prefix differences of the positions
of ones to generate run sums. Both check (1) before retaining the
tight edges. The three fresh lengths are at most the corresponding
memory lengths, so a successor specifies all fresh bits. One may
therefore recover the test data from the ten successive destinations
alone, even on a walk that repeats a vertex.

Consequently every internal tight ten-step block on the short scan
contains an unrealised
hole or slot. In contrast, without the two tests all the walks remain.
A tight cycle exists in each component and summing (1) around it gives
mean $51/4$. Thus the potential estimate alone is sharp for this graph.

\section{From zero surviving walks to the coefficient}

\paragraph{Telescoping.}
Let $M=n/24+O(1)$ be the full number of steps. Up to a bounded
number of endpoints the fresh positions partition the three bands
$(3n/8,n/2]$, $(n/2,2n/3]$, $(3n/4,n]$, respectively. The middle
population is $4M-H+O(1)$. The number of consecutive $I_2$ pairs
summing above $3n/4$ differs by at most one from $|A\cap(3n/8,n/2]|$.
Two terms above the cut always work, two at or below it never work,
and at most one pair crosses it. The sums are distinct and avoid
singletons, so the first and last populations together equal
$6M-S+O(1)$. Hence
\[
 \sum w=14M-2H-S+O(1).
\]
Let $E$ be the sum of residuals (1) on the short scan. They are
nonnegative on the remaining steps, so telescoping and $0\le\phi\le17$
give
\begin{align*}
 E &\le 51M-4\sum w+O(1)=-5M+8H+4S+O(1),\\
 E+8u+4v &\le 12D-5n/24+O(1). \tag{2}
\end{align*}
Merely dropping the left side in (2) recovers the coefficient
$1/2-5/288=139/288$ of Sonny's Theorem~B.
\newpage
\paragraph{Counting losses.}
Contract each strongly connected component of the tight graph to a
vertex of a directed acyclic graph. Give a nonsingleton component
weight nine and a singleton weight zero. Give each crossing edge
weight one. If $b(Q)$ is the vertex weight, compute in topological order
\[
 L(Q)=b(Q)+\max\bigl(\{0\}\cup\{1+L(P):P\to Q\}\bigr).
\]
The recurrence follows by considering the last edge of a path or
starting at $Q$. The two verifiers find $K=\max_Q L(Q)=31$.
As a check on the convention for weights, a maximising path recorded
in the independent audit has thirteen crossings and visits the
components of sizes six and seventy-three, giving $13+9+9=31$.

A maximal tight piece visits each component at most once.
Partition each visit into disjoint blocks of ten internal edges followed
by at most nine edges. A singleton has no internal edges. Thus the
remainder edges and crossing edges of the piece together number at
most $K$. Each complete block consumes at least one exception counted
by $u+v$. Distinct blocks use disjoint fresh positions in each stream
and holes and slots lie in different bands. No exception is charged twice.

Since positive residuals are integers, at most $E$ nontight edges
separate at most $E+1$ tight pieces. The length of the short scan is
$\floor{2n/15}-\floor{n/8}-1$. It follows that
\begin{align*}
 n/120-O(1)&\le K(E+1)+E+10(u+v)\\
            &\le31+32(E+8u+4v).
\end{align*}
Insert (2) to get $12D\ge5n/24+n/3840-O(1)$. Recalling that
$m=n/2-D+O(\sqrt n)$ proves Theorem~1, since
\[
 \frac12-\frac5{288}-\frac1{12\cdot3840}
 =\frac{139}{288}-\frac1{46080}
 =\frac{22240-1}{46080}=\frac{2471}{5120}.
\]

\section{Limitations and possible refinements}

The reduction in the coefficient is approximately $0.00002170$.
The resulting coefficient is still positive, so \E{} problem \#357
remains open. A ten-step obstruction concerns equality in a local
relaxation. It gives no iteration forcing the density to zero.

The proof loses information in two specific places. First, it charges
only one exception per rejected block, even if several disjoint pairs
of positions fail the tests. Second, the allowance of nine edges
is independent of the entry and exit vertices of a component. One
could test shorter walks with those vertices prescribed and use the
resulting allowances in the acyclic graph. Either change would require
fresh verification. The distinction between two sorts of savings matters here.
In the present accounting the coefficients of $u$ and $v$ after
multiplication by 32 are 256 and 128, well above the required 10.
Thus reducing the cost of exceptions alone would not change the
leading coefficient. To improve it within this method one must also
reduce the cost per unit of positive residual, or find a longer part
of the scan on which the tests can be justified.
\newpage
\appendix
\section{Verification guide}
Run from the ancillary directory with assertions enabled.
\begin{verbatim}
python -B verify.py quick
python -B verify.py full
\end{verbatim}
Both modes use Python, NumPy and SciPy. Full mode also requires a GNU
C++17 compiler. The tests used 64-bit Windows, Python 3.13.14, NumPy
2.3.5, SciPy 1.17.1 and GCC 15.2.0. On one logical processor, a measured
run took about 10 seconds and 180 MiB for quick mode and 53 seconds
and 323 MiB for full mode including compilation. Memory figures are
sampled sums of resident process sizes. Allow 1 GiB for variation.
The docstring of \texttt{verify.py} gives the binary formats and checksums; the file \texttt{LICENSE} gives the licence and attribution. The data and the C++ sources are bundled in \texttt{data.json}.

\paragraph{Quick.}
Check the hashes of Sonny's unmodified potential \src{10} and the saved
certificate of degrees and tight edges. Check the counts, memory shifts
and tight equalities. Recompute the components, longest weighted path,
walk table, cycle means and exact fractions. This mode does not establish
that all legal transitions were included.

\paragraph{Full.}
The forward implementation enumerates runs in signed window coordinates,
intersects sets of compatible masks, uses two depth-first passes for
components and tests walks forward. Independently, the second program
uses differences of prefix sums and the shifts in Section~4. It enumerates
by source, writes tight edges and degrees, and checks them against the
saved data. The Python stage uses SciPy components, backward relaxation
and reversed walks reconstructed at $q=100$. Both implementations check
Sonny's potential on every legal edge. The no-interlacing control counts
all walks and checks a cycle attaining the relaxed mean. All decisions
use integers or exact fractions.

\end{document}